%% file: main.tex
\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=15pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,microtype,xcolor}
\definecolor{link}{RGB}{18,69,104}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdfauthor={Jianuo Xu},
  pdftitle={A weighted Dini threshold for Lipschitz velocity in logarithmically enhanced planar Euler equations}]{hyperref}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\supp}{supp}

\newcommand{\R}{\mathbb R}

\newcommand{\Sclass}{\mathcal S(\R^2)}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\linf}[1]{\norm{#1}_{\infty}}
\newcommand{\mone}{m^{(1)}}
\newcommand{\mtwo}{m^{(2)}}

\newcommand{\eps}{\varepsilon}

\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\title{\bfseries A weighted Dini threshold for Lipschitz velocity\\[2pt]
  in logarithmically enhanced planar Euler equations}
\author{Jianuo Xu}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For inviscid active scalars on the plane we determine when a
Lipschitz velocity persists in a fixed class of continuous data.
The class is $W^{2,1}$ with the additional condition
$\sum_{j\ge0}\log^a(\e+j)\,\omega(2^{-j})<\infty$ on the modulus of
continuity, where $0\le a\le1$. If the Biot--Savart multiplier is
$\log^p(1+\log(1+|\xi|^2))$, all data in the class have a global
solution with continuously differentiable velocity for $0\le p\le a$.
For $p>a$, and for every positive power of the single logarithm,
for each prescribed time $T>0$ we construct a single arbitrarily
small datum whose velocity loses Lipschitz continuity at $T$.
The scalar remains continuous in the same space up to $T$ and
the velocity gradient grows as $1/(2(T-t))$. The initial scalar
in this construction fails every positive H\"older estimate at
the origin. We also construct smooth data with arbitrarily small
initial velocity gradient, a prescribed interval of smooth
existence and arbitrarily large strain early in this interval.
\end{abstract}
\begingroup
\small\tableofcontents
\endgroup
\clearpage
\input{01-introduction}
\input{02-operators}
\input{11-uniqueness}
\input{09-dini}

\input{10-reversal}
\input{12-inflation}
\input{08-formal}

\input{references}
\end{document}

%% file: 01-introduction.tex
\section{Introduction}\label{sec:intro}

Can a transported scalar remain small in a fixed Dini class while
its velocity loses Lipschitz continuity at a prescribed positive time?
For two families of logarithmic enhancements of the planar Euler
equation, the answer depends on how the Dini modulus is weighted.
We identify the threshold and give the asymptotic rate of the strain
in examples on the side where loss occurs.

\subsection{The equation and the data}

On $\R^2$ let $\Lambda=(-\Delta)^{1/2}$ and $J(x_1,x_2)=(-x_2,x_1)$.
We study the unforced inviscid equation
\begin{equation}\label{eq:model}
 \partial_t\theta+u\cdot\nabla\theta=0,\qquad
 u=V_m\theta=J\nabla\Lambda^{-2}m(\Lambda)\theta,\qquad
 \theta(0,\cdot)=f
\end{equation}
for real scalars. We take
\begin{equation}\label{eq:families}
 \mone_p(r)=[\log(1+r^2)]^p,\qquad
 \mtwo_p(r)=[\log(1+\log(1+r^2))]^p,\qquad p>0 .
\end{equation}
At $p=0$ either family denotes the Euler law $m=1$.
All logarithms are natural. For $f\in\Sclass$ our conventions are
\begin{equation}\label{eq:fourier}
 \widehat f(\xi)=\int_{\R^2}\e^{-\ii x\cdot\xi}f(x)\dd x,\qquad
 V_m f(x)=\frac{1}{(2\pi)^2}\int_{\R^2}\e^{\ii x\cdot\xi}
                 \frac{\ii J\xi}{|\xi|^2}m(|\xi|)\widehat f(\xi)\dd\xi .
\end{equation}
The velocity symbol is set to zero at the origin. No mean condition
is needed since $|\xi|^{-1}$ is locally integrable on the plane.
In particular $\operatorname{curl}u=\partial_1u_2-\partial_2u_1
=-m(\Lambda)\theta$. For rough solutions we use the same symbol and
write the transport term as $\operatorname{div}(\theta u)$.
Section~\ref{sec:weak} specifies the flux and the time traces.

For $0\le a\le1$ define
\begin{equation}\label{eq:dini}
 \begin{split}
 \Omega_j(f)&=\sup_{|h|\le2^{-j}}\linf{f(\cdot+h)-f},\qquad
 L_j=\log(\e+j),\\
 \norm f_{\mathcal D_a}&=\linf f+\sum_{j\ge0} L_j^a\Omega_j(f),
 \qquad \mathcal X_a=W^{2,1}(\R^2)\cap\mathcal D_a .
 \end{split}
\end{equation}
We use bounded continuous representatives in $\mathcal D_a$ and the
sum norm on $\mathcal X_a$. At $a=0$, dyadic subdivision of the
Dini integral gives ordinary Dini continuity. We write $C_b^k$ for
functions with bounded continuous derivatives through order $k$,
$C_b=C_b^0$, and $|\cdot|_{\rm op}$ for the Euclidean operator norm.

\subsection{The threshold}

\begin{theorem}[Persistence and loss of Lipschitz velocity]\label{thm:dini}
Fix $0\le a\le1$.
\begin{enumerate}
\item For $m=\mtwo_p$ with $0\le p\le a$, every real $f\in\mathcal X_a$
gives a global solution
\[
 \theta\in C([0,\infty),\mathcal X_a),\qquad
 u\in C([0,\infty),C_b^1).
\]
The solution depends continuously on $f$ in these topologies on
each finite time interval.
\item For $m=\mone_p$ with $p>0$, or $m=\mtwo_p$ with $p>a$,
let $T,\eps>0$ be arbitrary. There is a real compactly supported
$f\in\mathcal X_a$ giving a solution with
\[
 \theta\in C([0,T],\mathcal X_a),\qquad
 \sup_{0\le t\le T}\norm{\theta(t)}_{\mathcal X_a}<\eps,\qquad
 u\in C([0,T),C_b^1)\cap C([0,T],C_b).
\]
The velocity at $T$ fails to be Lipschitz at the origin. Moreover
\begin{equation}\label{eq:halflimit}
 \lim_{t\uparrow T}(T-t)Du(t,0)=
        \begin{pmatrix}1/2&0\\0&-1/2\end{pmatrix},\qquad
 \lim_{t\uparrow T}(T-t)\sup_x |Du(t,x)|_{\rm op}=\tfrac12.
\end{equation}
The scalar is odd in each variable, nonpositive in the first quadrant
and smooth in space off the origin. For every $t\in[0,T]$ and every
$\alpha>0$,
\[
 \limsup_{x\to0}\frac{|\theta(t,x)-\theta(t,0)|}{|x|^\alpha}=\infty .
\]
\end{enumerate}
In both cases take $S>0$ finite with $[0,S]$ in the stated time
domain, allowing $S=T$ in part~2. Every distributional
solution on this interval with the same initial trace and scalar in
$L^3([0,S],L^2_x)$ agrees with $\theta$, requiring in addition
$L^\infty([0,S],L^1_x)$ for Euler. Equality at the endpoints is
understood through the continuous distributional traces.
\end{theorem}

For the families considered here the dividing condition is
\[
                 \sup_{j\ge0}\frac{m(2^j)}{L_j^a}<\infty .
\]
Indeed $m(2^j)$ grows like $(1+j)^p$ for the single logarithm
and like $L_j^p$ for the double logarithm. The condition suffices
at a fixed time by cancellation in each frequency band.
Its failure poses a dynamical question. The initial velocity in
part~2 belongs to $C_b^1$, and a single solution starting from this
datum reaches a trace with $u_2(T,(0,y))/y\to-\infty$ as $y\downarrow0$.
By Corollary~\ref{cor:approx}, smooth compact data approximate this
evolution in $C([0,T],\mathcal X_a)$. Their velocities converge in
$C([0,T'],C_b^1)$ for every $T'<T$, while their terminal gradients
at the origin diverge in norm.

\subsection{Relation to earlier regularity and uniqueness results}

For Euler, Cozzi and Harrison~\cite[Section~5]{CH} proved global
propagation of $W^{2,1}$ vorticity under a Dini condition.
Danchin and Jeong~\cite[Theorem~1.1]{DJ} obtained global
well-posedness in $W^{2,1}$ alone, with control of the vorticity
in $\dot B^0_{\infty,1}$. Shikh Khalil~\cite{SK} studied
propagation and loss of moduli of continuity of Euler vorticity
beyond the Dini range. In Theorem~\ref{thm:dini} the scalar retains
its weighted Dini regularity in both cases. The extra multiplier
in the velocity gradient determines what this regularity implies
for the flow.

Chae, Constantin and Wu~\cite[eq.~(1.9) and Theorem~1.3]{CCW}
proved global regularity on $\R^2$ for the exact $\mtwo_p$,
$0\le p\le1$, with data in $L^1\cap L^\infty\cap B^s_{q,\infty}$,
$s>1$, $2<q\le\infty$, using inhomogeneous Besov spaces. Negating
their scalar gives our sign convention. For wider classes of symbols
there are Osgood criteria in the periodic setting
\cite[Section~6]{DKSV} and on the plane
\cite[Theorem~2.1 of the preprint]{Elg}. Here the integral
\[
                 \int_2^\infty\frac{\dd r}{r\log r\,m(r)}
\]
diverges precisely for Euler and the double logarithm up to power
one. This agrees with the threshold for $\mathcal X_1$. When
$a<p\le1$ for the double logarithm, loss in part~2 coexists with
global regularity for all Schwartz data
(Theorem~\ref{thm:continuation}). In every example of part~2 the
failure of positive H\"older regularity at the origin is already
present at time zero. The question of smooth breakdown beyond the
Osgood range remains open here.

Tan, Xue and Xue~\cite[Theorem~1.1]{TXX} give a global theory for
integrable bounded scalars under hypotheses that include the double
logarithm with $0<p\le1$. The resulting velocity modulus is Osgood.
In, Kim, Kim and Lee~\cite[Theorem~1]{IKKL} prove uniqueness within
generalized mean oscillation classes under kernel and Osgood
hypotheses. Our comparison uses a Lipschitz reference velocity.
The competing scalar need only meet the integrability conditions
of Theorem~\ref{thm:dini}, without a sign, symmetry or energy
condition. In part~2 this comparison ends at $T$.

\subsection{How the threshold and the rate arise}

Section~\ref{sec:local} gives the kernel estimates and smooth
transport theory. For uniqueness in Section~\ref{sec:weak} we
represent the multiplier of a relative energy as a signed
superposition of resolvents. For $p>1$ the stream function symbol
vanishes at zero. A low-frequency correction to the comparison
energy keeps it positive there and leaves the equation unchanged.
Proposition~\ref{prop:weak} applies on every $[0,T']$ with $T'<T$.
This avoids integrating the divergent strain in \eqref{eq:halflimit}
up to $T$.

For persistence, the inverse flow shifts the modulus sequence by at
most $\lceil I(t)/\log 2\rceil$ places, where
$I(t)=\int_0^t\linf{Du(s)}\dd s$. This gives
$I'\le C_f(1+I)\log^p(\e+I)$ in Section~\ref{sec:dini}.
To propagate the scalar Hessian in $L^1$ we need the velocity
Hessian in $L^2$. Testing the difference between $f$ and its
mollification at scale $2^{-j}$ against its negative Laplacian
controls the entire Fourier tail
\[
 \int_{|\xi|\ge c2^j}|\xi|^2|\widehat f(\xi)|^2\dd\xi
          \le C\Omega_j(f)\norm{\Delta f}_1 .
\]
Summation by parts absorbs the squared multiplier and also controls
the tails needed for strong convergence.

For loss, Section~\ref{sec:reverse} starts at the singular trace and
runs in the time variable $s=T-t$, negating both fields. Thin layers
at distances of order $2^{-j}$ from zero have initial amplitudes
$\log\log j/(j\log j\,m(2^j))$ and aspect ratios $1/\log\log j$.
The scalar series converges in $\mathcal X_a$ while the individual
positive contributions $q_j(0)$ to the central strain are comparable
to $1/(j\log j\log\log j)$. The larger layers exert a strain
$P_j=\sum_{J\le i<j}q_i$ on layer $j$. The contribution of that layer satisfies
$q'_j=(-b_jP_j+E_j)q_j$, with $b_j\to4$ and $E_j\to0$ uniformly
in time and in the upper cutoff. The factor four comes from the
radial derivative of the mixed kernel and the orientation of the
layers. For $Q_n=\sum_{j=J}^n q_j$ the identity
\[
         2\sum_{j=J}^n q_jP_j=Q_n^2-\sum_{j=J}^n q_j^2
\]
leads to the differential inequalities \eqref{eq:ric}. They give
$\lim_{s\downarrow0}s\lim_{n\to\infty}Q_n(s)=1/2$.
Control of the gradient on each annulus yields the same constant
for the spatial supremum.

\subsection{Early growth from smooth data}

For smooth data we give a separate result on the velocity gradient.
A smooth solution on a closed interval has jointly smooth fields,
with one-sided time derivatives at the endpoints and all spatial
Schwartz seminorms of the scalar uniformly bounded.
For the quantitative bounds below put
\[
 |x|_\square=\max(|x_1|,|x_2|),\qquad
 \mathcal L(u)=\sup_x\norm{Du(x)}_{\square\to\square}.
\]
We use the multilinear norm induced by $|\cdot|_\square$ for $D^b g$
in $L^1$ and the sum of squares of all partial derivatives in
\begin{equation}\label{eq:velocity-energy}
 \mathcal E_m(g)=\int_{\R^2}|\xi|^2m(|\xi|)^2|\widehat g(\xi)|^2\dd\xi
   =(2\pi)^2\norm{D^2 V_m g}_2^2 .
\end{equation}

\begin{theorem}[Early inflation with a prescribed lifespan]\label{thm:pulse}
Fix either family with $p>0$. Let $S,\eps,B>0$. There is a real
$f\in C_c^\infty(\R^2)$, odd in both coordinates and zero near the
origin, with a smooth solution on $[0,S]$. At some $0<T<S$ one has
\begin{align}
 &(B+2)T<\eps,\qquad
 \mathcal L(u(0))\le\eps,\qquad \mathcal L(u(T))>B,\label{eq:pulse}\\
 &\sup_{0\le t\le T}\mathcal L(u(t))\le B+2,\qquad
 \sup_{0\le t\le T}\mathcal E_m(\theta(t))\le\eps .\label{eq:pulseE}
\end{align}
Throughout $[0,S]$ the scalar vanishes for $|x|_\square\ge\eps$, and
\[
 \max\big\{\linf{\theta(t)},\linf{u(t)},\norm{\theta(t)}_1,
   \norm{D\theta(t)}_1,\norm{D^2\theta(t)}_1\big\}\le\eps .
\]
One can in addition keep $\linf{\operatorname{curl}u(t)}\le\eps$ on
$[0,S]$ and $\norm{u(t)}_{H^2}\le\eps$ on $[0,T]$.
\end{theorem}

In particular $\int_0^T\mathcal L(u(t))\dd t<\eps$. The scalar
$W^{2,1}$ bounds hold through $S$. Corollary~\ref{cor:weakmod}
also gives smallness of the modulus sum with weights
$m(2^{j+1})-m(2^j)$, which for $\mone_1$ gives ordinary Dini
smallness. In general these weights can be much smaller than the
$m(2^j)$ needed to sum the full velocity gradient.

For planar Euler, Elgindi and Masmoudi~\cite[Theorem~7.1]{EM}
proved $C^1\cap L^2$ velocity norm inflation for smooth compact
data. Bourgain and Li~\cite[Theorem~1.5]{BL} proved strong
ill-posedness in integer $C^k$ spaces. For periodic Euler,
Jo and Kim~\cite[Theorem~A]{JoK} found a single initial velocity
in $C^1\cap H^2$ for which both norms become unbounded on every
initial time interval. Their use of an angular cancellation in a
region stirred by a separate component is relevant to the annuli below.
Theorem~\ref{thm:pulse} keeps the $H^2$
norm small through the increase in the Lipschitz seminorm for
each of the enhanced laws. Related constructions for different
velocity laws include the critical Sobolev results of Kwon~\cite{Kwon}
for logarithmic weakening of the Euler multiplier and Jeong and
Kim~\cite{JK} for SQG.

In Section~\ref{sec:pulse} we insert successive annuli into an Euler
solution. Each annulus contributes zero initial strain at the origin
and acquires strain proportional to a small accumulated deformation.
Its energy cost is quadratic in its amplitude. We then transfer the finite
construction to \eqref{eq:model}. Proposition~\ref{prop:shadow}
shows that the law with symbol $m(Lr)/m(L)$ converges to Euler along
smooth solutions on any prescribed finite interval. Returning to the
original multiplier scales the initial scalar to $f(L\,\cdot)/m(L)$
and preserves physical time. The companion paper~\cite{Companion}
studies the time required for growth of the scalar gradient from
smooth data. The proofs here are independent of that work.

%% file: 02-operators.tex
\section{Velocity kernels and smooth transport}\label{sec:local}

We first collect estimates for both families, including $p=0$.
The mixed derivative near the origin controls the direction and
rate of deformation of small layers. We identify its sign and
logarithmic derivative by rescaling the kernel.

\subsection{Frequency localization}

Write $F(q)=m(\sqrt q)$ and $P(q)=F(q)/q$ for $q>0$.
For $p>0$, $F(q)=q^p(1+O(q))$ at zero, with a smooth positive
factor multiplying $q^p$. This follows by taking the Taylor
expansion of $b(q)=\log(1+q)$ and of $b(b(q))$. Both functions
are increasing and concave, so $m(\lambda r)\le\lambda^{2p}m(r)$
for $\lambda\ge1$. Also
\begin{equation}\label{eq:moderate}
 m(\e^{s+v})\le C(1+v)^p m(\e^s)\qquad(s,v\ge0).
\end{equation}
Indeed both $b(\e^{2s})$ and $b(b(\e^{2s}))$ have derivative at
most two and are bounded below by a positive constant for $s\ge0$.
For any integer $a\ge1$ we have $|(r\partial_r)^a m(r)|\le C_a m(r)$.
Near zero use the smooth factor above. For $s=\log r\ge1$ use
$b(\e^{2s})=2s+\log(1+\e^{-2s})$ and the chain rule. These
formulas also give $m(\lambda r)/m(\lambda)\to1$ as
$\lambda\to\infty$ for each $r>0$.

Let $K$ be the inverse Fourier transform of $\ii J\xi P(|\xi|^2)$.
Choose a smooth radial partition of unity
$\sum_{j\in\mathbb Z}\chi(2^{-j}\xi)=1$ for $\xi\ne0$, where
$\chi$ is supported in $1/2\le|\xi|\le2$. Let $K_j$ be the kernel
with the $j$th cutoff inserted. For integers $a,A\ge0$,
\begin{equation}\label{eq:dyadic}
 |D^a K_j(x)|\le C_{a,A}2^{(1+a)j}m(2^j)(1+2^j|x|)^{-A}.
\end{equation}
In fact after scaling $\xi=2^j\eta$ and removing the prefactor,
the amplitudes on the fixed annulus have all derivatives uniformly
bounded by the preceding estimates. Integration by parts gives
\eqref{eq:dyadic}. The sum for $j<0$ converges uniformly and the
one for $j\ge0$ converges in $L^1$ by \eqref{eq:moderate}. Testing
in frequency identifies the sum on the whole plane, since the
symbol is locally integrable at zero. The same argument after
multiplication by $\widehat g$ gives $V_m g=K*g$ for
$g\in L^1\cap L^\infty$ in distributions, with uniform convergence
of the velocity series.

Each $DK_j$ has integral zero. For bounded Lipschitz $g$ we obtain
\begin{equation}\label{eq:banddu}
 \linf{DK_j*g}\le C m(2^j)
       \min\{\linf g,2^{-j}\linf{\nabla g}\}.
\end{equation}
For the second bound subtract $g(x)$ from $g(x-y)$ inside the
convolution and integrate the first absolute moment. For $j<0$
we can always use $C2^{2j}\norm g_1$ by \eqref{eq:dyadic}.

\subsection{The mixed derivative}

\begin{proposition}\label{prop:mixed}
Off zero, $K(x)=-Jx\,k(|x|)$ with $k$ smooth and
\begin{equation}\label{eq:globalK}
              |D^aK(x)|\le C_a |x|^{-1-a}m(1/|x|),\qquad a\ge0 .
\end{equation}
Put
\begin{equation}\label{eq:h}
 h_*(r)=-k'(r)/r,\qquad
 H(x)=x_1x_2h_*(|x|)=-\partial_1(K(x))_1\quad (x\ne0).
\end{equation}
Then
\begin{equation}\label{eq:hr}
 h_*(r)=\frac{m(1/r)}{\pi r^4}(1+o(1)),\qquad
           \frac{rh_*'(r)}{h_*(r)}\longrightarrow-4
                    \qquad(r\downarrow0).
\end{equation}
For $g\in\Sclass$ with $g(0)=0$,
\begin{equation}\label{eq:mixed}
             -\partial_1(V_m g)_1(0)=\int_{\R^2}H(x)g(x)\dd x .
\end{equation}
\end{proposition}

\begin{proof}
For $\lambda>0$ the kernel for $m(\lambda r)/m(\lambda)$ is
\[
            K^{[\lambda]}(x)=\frac{K(x/\lambda)}{\lambda m(\lambda)} .
\]
The proof of \eqref{eq:dyadic} applies uniformly to these symbols.
On $1/2\le|x|\le2$ their differentiated kernels are thus sums of
terms bounded by
\[
 C_{a,A}2^{(1+a)j}(1+2^j)^{-A}\max(1,2^{2pj}).
\]
This is summable for $A>1+a+2p$. It gives smoothness off zero
and \eqref{eq:globalK} by taking $\lambda=1/|x|$ and evaluating
the rescaled kernel at $x/|x|$. On each fixed frequency annulus
dominated convergence gives the Euler limit for every derivative.
The summable bound therefore gives convergence on the spatial
annulus in every $C^a$ norm. The limiting kernel is
\[
 K_E(x)=\int_0^\infty J\nabla\left((4\pi t)^{-1}
                        \e^{-|x|^2/(4t)}\right)\dd t
              =-\frac{Jx}{2\pi|x|^2}.
\]
The heat integral agrees with the Euler symbol by Fourier
transformation against Schwartz tests. The time integrals of
the absolute values in the two variables are bounded by
$C/|x|$ and $C/|\xi|$, respectively.

Orthogonal covariance $K(Ox)=(\det O)O K(x)$ follows from the
symbol, giving the asserted radial form by rotations and reflection.
For $K^{[\lambda]}$ the radial factor is
$k(r/\lambda)/(\lambda^2m(\lambda))$, converging in $C^2$ near
one to $1/(2\pi r^2)$. Applying $-r^{-1}\partial_r$ gives
\[
        \frac{h_*(r/\lambda)}{\lambda^4m(\lambda)}
                         \longrightarrow\frac1{\pi r^4}
                  \quad\text{in }C^1\text{ near }1 .
\]
Evaluation at one proves both limits in \eqref{eq:hr}. Thus $k$
is strictly decreasing and $h_*$ strictly positive at small radii.

Finally differentiate the convolution on the scalar and integrate
by parts outside the disk of radius $\delta$. Its boundary term
is $O_g(\delta m(1/\delta))$ by $g(0)=0$. The same vanishing
and \eqref{eq:globalK} give absolute convergence since
$\int_0^1m(1/r)\dd r<\infty$. Evenness of $H$ under $x\mapsto-x$
gives \eqref{eq:mixed}.
\end{proof}

\subsection{Smooth approximation and continuation}

\begin{proposition}\label{prop:local}
Real Schwartz data for \eqref{eq:model} have a unique maximal
smooth solution. If the maximal time is finite the scalar gradient
is unbounded in supremum norm before that time. The flow preserves
area, transports the scalar and respects each coordinate reflection
in which the datum is odd.
\end{proposition}

\begin{proof}
Split $K$ smoothly at unit distance. The near kernel lies in $L^1$,
and the far kernel has bounded derivatives of all orders, including
order zero, by \eqref{eq:globalK}. Moving derivatives onto the
input only in the near term gives, for $g\in L^1\cap C_b^k$,
\begin{equation}\label{eq:soft}
             \linf{D^k V_m g}\le C_k(\linf{D^k g}+\norm g_1),
                    \qquad k\ge0 .
\end{equation}
The symbol gives $\operatorname{div}V_m g=0$. Thus for smooth
inputs with bounded Schwartz seminorms the corresponding flows
exist on the full time slab by bounded speed and bounded derivative,
and the Jacobian equation gives determinant one.

Set $\theta_0(t)=f$ and transport $f$ by $u_j=V_m\theta_j$ to
obtain $\theta_{j+1}$. Every iterate preserves $\norm f_1$ and
$\linf f$, so all speeds are uniformly bounded. Fix
$B=2(1+\linf{\nabla f})$. If $\linf{\nabla\theta_j}\le B$, then
\[
 \norm{\nabla\theta_{j+1}(t)}_q
    \le \norm{\nabla f}_q \exp\big(C(B+\norm f_1)t\big),
                     \qquad q=1,\infty ,
\]
by the gradient equation along paths and \eqref{eq:soft}.
On an interval where the exponential is at most two this gives
both bounds uniformly in $j$. On the same interval the differences
$e_j(t)=\norm{\theta_{j+1}(t)-\theta_j(t)}_{L^1\cap L^\infty}$
obey $e_j(t)\le C_f\int_0^t e_{j-1}(s)\dd s$ for $j\ge1$. Indeed
their source is $-(u_j-u_{j-1})\cdot\nabla\theta_j$. Thus the
series of differences converges by the factorial bound.

For each $k\ge2$ assume the lower derivatives are uniformly bounded.
After $k$ differentiations only $Du_j$ times $D^k\theta_{j+1}$
and $D^k u_j$ times $D\theta_{j+1}$ can contain a derivative of
order $k$. By \eqref{eq:soft} the maximum $A(t)$ of the scalar
derivative norms of order $k$ over any finite initial segment of
iterates satisfies
\[
             A(t)\le\linf{D^k f}+C_{k,f}\int_0^t(1+A(s))\dd s .
\]
Gronwall proves the induction. All spatial weights on the scalar
derivatives can now be included by commuting
$(1+|x|^2)^{b/2}D^k$ through transport. The weight has bounded
logarithmic derivative, and the remaining products place the weight
on a scalar derivative of order at most $k$. The resulting finite
system of bounds through order $k$ closes by Gronwall for each $b$.

The equations bound the time derivatives of every spatial derivative.
Compactness on bounded sets and the higher weights at infinity
upgrade the uniform limit to convergence in all spatial Schwartz
seminorms uniformly in time. By \eqref{eq:soft} we can pass to the
transport equation and then differentiate it repeatedly in time.
For two solutions the same difference inequality with their own
difference under the integral gives uniqueness by Gronwall. The
construction time depends only on $\norm f_1$ and the gradient bound,
so restarting gives continuation. Finally, for a coordinate reflection
$R$, $V_m(-g\circ R)=R(V_mg)\circ R$. Uniqueness propagates oddness,
so the flow commutes with $R$. With both symmetries each quadrant
is invariant and the velocity derivative at zero is diagonal with
trace zero.
\end{proof}

\begin{theorem}\label{thm:continuation}
For the double logarithm with $0\le p\le1$, including Euler, the
smooth solutions of Proposition~\ref{prop:local} are global.
\end{theorem}

\begin{proof}
Set $Y(t)=1+\log(1+\linf{\nabla\theta(t)})$. Compare gradients by
transport between any two times in both directions, using Euclidean
operator norms for $Du$. The change of $Y$ in absolute value is at
most the integral of $\linf{Du}$ between those times. In particular
$Y$ is locally absolutely continuous. Choose the least integer
$n\ge0$ with $2^n\ge1+\linf{\nabla\theta(t)}$. Then
$1+n\le C Y$ and $m(2^j)\le C\log^p(\e+j)$ for $j\ge0$.
Summing \eqref{eq:banddu} gives
\[
 \linf{Du(t)}\le C\left(\norm f_1+
 (1+n)\linf f\log^p(\e+n)
 +\sum_{k\ge1}2^{-k}\log^p(\e+n+k)\right)
 \le C_f Y\log^p(\e Y).
\]
Here negative frequencies use the mass bound and the last sum
uses $\log(\e+n+k)\le\log(\e+n)+k$. Since
$\int_1^\infty \dd y/(y\log^p(\e y))=\infty$, integration of
the differential inequality excludes unbounded $Y$ at a finite
time. Proposition~\ref{prop:local} concludes the proof.
\end{proof}

%% file: 11-uniqueness.tex
\section{Uniqueness with a reference solution}\label{sec:weak}

For the rest of the analysis we allow nonsmooth scalars. A
distributional solution with initial value $f$ satisfies
\[
 \int_0^S\!\int_{\R^2}
    \theta(\partial_t\varphi+V_m\theta\cdot\nabla\varphi)\dd x\dd t
       +\int_{\R^2} f(x)\varphi(0,x)\dd x=0
\]
for all smooth tests compactly supported in $[0,S)\times\R^2$.
The velocity is given by the symbol in \eqref{eq:fourier}, defined
by low and high frequencies as follows. For $p>0$ the low velocity
multiplier on $|\xi|\le1$ is in $L^2$, since
$\int_0^1m(r)^2\dd r/r<\infty$. Thus its product with the Fourier
transform of an $L^2$ scalar is integrable. For $p=0$ use
$\linf{\widehat\theta}\le\norm\theta_1$ there. At high frequencies the
operator maps $L^2$ to $H^{1/2}$, hence to $L^4$. Consequently the
flux belongs to $L^{3/2}([0,S],L^2+L^{4/3})$ for the class of
Theorem~\ref{thm:dini}. Each such solution has a continuous trace in
distributions by the equation.

\begin{proposition}\label{prop:weak}
Let $\Theta$ be a distributional solution in the indicated class with
$\Theta\in L^\infty([0,S],H^1)$ and
$U=V_m\Theta\in L^1([0,S],W^{1,\infty})$.
Every solution in the indicated class with the same initial trace
equals $\Theta$.
\end{proposition}

\begin{proof}
Let $g=\theta-\Theta$, $\mathcal F_0=\theta V_m\theta-\Theta U$
and define, for $z>0$,
\[
 \zeta(z)=
 \begin{cases}
  0 & (0\le p\le1),\\
  (1+z)^{-1}-(2+z)^{-1} & (p>1),
 \end{cases}
 \qquad Q(z)=P(z)+\zeta(z).
\]
In formulas for operators we write $Q$ for $Q(-\Delta)$ and use the
same convention for $P,\zeta$. Only the comparison energy is modified.
In particular $V_m g=J\nabla Qg-Z$ with $Z=J\nabla\zeta g$.

\paragraph{The energy identity.}
The energy $E=\frac12\norm{Q^{1/2}g}_2^2$ has an absolutely continuous
representative with $E(0)=0$ and
\begin{equation}\label{eq:energy}
 E'=\int \mathcal F_0\cdot\nabla Qg
   =\int g(U-Z)\cdot\nabla Qg-\int\Theta Z\cdot\nabla Qg .
\end{equation}
We give the justification because for small exponents the homogeneous
low-frequency part needs care. The distributional identity
\[
 \widehat g(t,\xi)=-\ii\xi\cdot\int_0^t
                       \widehat{\mathcal F_0}(s,\xi)\dd s
\]
holds locally in frequency. The integrated flux on the right is
continuous in $L^2$ on bounded frequency sets by Plancherel and
Hausdorff--Young. The bounds on $zQ(z)$ and $\sqrt{zQ(z)}$ near zero
therefore control the low-frequency parts of $\nabla Qg$ and
$Q^{1/2}g$ continuously in $L^2$, with zero initial value.
At high frequency $\nabla Qg\in L^3_t H^{1/2}_x$.
First differentiate the quadratic energy restricted to
$1/j<|\xi|<j$. Its derivative pairs $\mathcal F_0$ with the
corresponding projection of $\nabla Qg$. The low-frequency projections
converge in $L^3_t(L^2\cap L^4)$ by the $L^2$ bound and bounded Fourier
support. The high-frequency projections converge in the same space
by the $H^{1/2}$ bound. Thus the integrated identity passes to the
limit. The second equality in \eqref{eq:energy} is the pointwise
orthogonality $J\nabla Qg\cdot\nabla Qg=0$.

\paragraph{A signed superposition of resolvents.}
There exists a signed measure $\nu$ on $[0,\infty)$ such that
\begin{equation}\label{eq:res}
 Q(z)=\int\frac{\dd\nu(b)}{z+b},\qquad
 \int\frac{\dd|\nu|(b)}{z+b}\le C_m Q(z).
\end{equation}
At $p=0$ take the unit mass at zero. For $p>0$ extend $F$ using the
principal logarithms and power to $\mathbb C\setminus(-\infty,0]$.
Each logarithm of one plus the previous argument maps the upper
half-plane into itself. In particular the powers are well defined
there and respect conjugation in the lower half-plane. Take
\[
 \dd\nu(b)=\frac{\operatorname{Im}F(-b+\ii0)}{\pi b}\dd b
                +\one_{\{p>1\}}(\delta_1-\delta_2).
\]
Apply Cauchy's formula to $F(w)/w$ on a slit annulus, indenting the
cut at $-1$ and also at $\e^{-1}-1$ for the double logarithm.
The integral on the small circle vanishes at rate $O(r^p)$.
At the finite branch points at most powers of the logarithm of the
distance occur. The integral at infinity tends to zero because
$F(w)/w$ decays there uniformly. The two boundary values across the
cut give the displayed density for $P$, and the atoms give $\zeta$.
The density is $O(b^{p-1})$ at zero and
$O(b^{-1}(1+\log b)^C)$ at infinity. For $p\le1$ it is nonnegative.
For $p>1$ its negative part has bounded support, since the argument
of the inner quantity raised to the power $p$ tends to zero for
large $b$. The absolute resolvent integral is then bounded near
$z=0$, where $Q(z)$ has a positive lower bound. At infinity the
negative part contributes $O(1/z)$ and $Q(z)\ge c/z$. Continuity and
strict positivity on compact positive intervals give
\eqref{eq:res}.

\paragraph{Strain in the relative energy.}
At almost every time let $h_b=(b-\Delta)^{-1}g$. When $b=0$ only
the gradient is needed. Equation \eqref{eq:res} and Plancherel give
\[
 \int \norm{\nabla h_b}_2^2\dd|\nu|(b)\le C_m E .
\]
Moreover $\int\norm{\nabla h_b}_2\dd|\nu|(b)<\infty$ by
Cauchy--Schwarz on $[0,1]$ and the bound $C b^{-1/2}\norm g_2$
above one. This justifies representing $\nabla Qg$ as the integral
of $\nabla h_b$ in $L^2$. For a bounded Lipschitz divergence-free
vector field $A$, insert $g=(b-\Delta)h_b$ and integrate by parts.
The terms with $A\cdot\nabla(h_b^2)$ and
$A\cdot\nabla|\nabla h_b|^2$ integrate to zero. The result is
\[
 \int g A\cdot\nabla h_b
    =\int (\nabla h_b)^\top(\mathrm{Sym}\,DA)\nabla h_b .
\]
For $b=0$ use the same identity on frequency annuli and pass in
$L^2$ for $g$ and in $H^1$ for $\nabla h_0$. At $b>0$ ordinary
$H^2$ approximation suffices. It follows that
\begin{equation}\label{eq:relative}
 \left|\int g A\cdot\nabla Qg\right|
 \le C_m\linf{\mathrm{Sym}\,DA} E .
\end{equation}

If $p>1$ then $Q$ is bounded and
\[
 \int_{\R^2}\frac{|\xi|^2\zeta(|\xi|^2)^2}{Q(|\xi|^2)}\dd\xi<\infty,
 \qquad |\xi|^2\zeta(|\xi|^2)\in L^2_\xi .
\]
Indeed $\zeta(z)=O(z^{-2})$ as $z\to\infty$ and $Q(z)\ge c/(1+z)$.
Thus $\norm{Qg}_2+\linf Z\le C_m\sqrt E$ and
$\linf{DZ}\le C_m\norm g_2$. Using $\operatorname{div}Z=0$ gives
\[
 \left|\int\Theta Z\cdot\nabla Qg\right|
 =\left|\int Qg Z\cdot\nabla\Theta\right|
 \le C_m\norm{\nabla\Theta}_2 E .
\]
This also holds trivially when $\zeta=0$. The integration by parts
for the nonzero correction uses $Qg,\Theta\in H^1$ at almost every
time. Apply \eqref{eq:relative} to $A=U-Z$ in \eqref{eq:energy} to
obtain
\[
 |E'|\le C_m(\linf{\mathrm{Sym}\,DU}+\norm g_2+\norm{\nabla\Theta}_2) E .
\]
The coefficient is integrable and $E(0)=0$. Hence $E=0$, which
implies $g=0$ by strict positivity at nonzero frequencies.
\end{proof}

This comparison applies on every compact interval preceding a first
singular time. If the solution is continuous there up to that time
in distributions, all competitors defined through it have the same
terminal trace. No integrability of the reference Lipschitz seminorm
through the endpoint is required for this use.

%% file: 09-dini.tex
\section{Global propagation in weighted Dini spaces}\label{sec:dini}

We prove the first assertion of Theorem~\ref{thm:dini}. Throughout
this section $m=\mtwo_p$ and $0\le p\le a\le1$. All constants may
depend on $p$ and $a$. Write $V=V_m$.

\subsection{A modulus bound along the flow}

For $j\ge0$ the cancellation in \eqref{eq:banddu} gives the
stronger estimate
\begin{equation}\label{eq:mod-band}
 \linf{DK_j*f}\le C m(2^j)\Omega_j(f)\le C L_j^p\Omega_j(f).
\end{equation}
Indeed $|f(x-y)-f(x)|\le(1+2^j|y|)\Omega_j(f)$ by subdividing
the segment from $x-y$ to $x$. Integrate against \eqref{eq:dyadic}.
Use $C2^{2j}\norm f_1$ for the negative bands.

For smooth solutions set $I(t)=\int_0^t\linf{Du(s)}\dd s$ with
Euclidean operator norms. The inverse flow has Lipschitz seminorm
at most $\e^{I(t)}$. Put $n=\lceil I(t)/\log2\rceil$. Thus
\[
 \Omega_j(\theta(t))\le
 \begin{cases}
  2\linf f & (j<n),\\
  \Omega_{j-n}(f) & (j\ge n).
 \end{cases}
\]
Since $L_{k+n}^p\le C L_k^p L_n^p$,
\begin{equation}\label{eq:dini-flow}
 I'(t)\le C\big(\norm f_1+\norm f_{\mathcal D_a}\big)
       (1+I(t))\log^p(\e+I(t)).
\end{equation}
The reciprocal of the last factor including $1+I$ has divergent
integral, so $I$ stays bounded on any fixed finite time interval
uniformly for bounded initial norms. The same calculation for
$a$ in the modulus sum bounds the evolved $\mathcal D_a$ norm.
If the data converge in $\mathcal D_a$ and their $L^1$ norms are
uniformly bounded, the initial modulus sums have uniformly small
tails. The same holds after transport on each compact time interval
because the shift $n$ is uniformly bounded there.

\subsection{The second derivative estimate}
There is a direct way to keep the multiplier in the Hessian of the
velocity. Let $\rho$ be a nonnegative smooth mollifier supported on
the unit disk, of mass one, and let
$h_j=f-2^{2j}\rho(2^j\cdot)*f$.
For a Schwartz scalar $f$,
\[
 \norm{\nabla h_j}_2^2=-\int h_j\Delta h_j
    \le 2\Omega_j(f)\norm{\Delta f}_1 .
\]
Take $c$ sufficiently large so that $|\widehat\rho|\le1/2$
outside the disk of radius $c$. Plancherel gives
\begin{equation}\label{eq:tail-est}
 \int_{|\xi|\ge c 2^j}|\xi|^2|\widehat f(\xi)|^2\dd\xi
 \le C \Omega_j(f)\norm{\Delta f}_1.
\end{equation}
The increments $L_j^{2p}-L_{j-1}^{2p}$ are bounded and tend to zero.
Summing by parts, using $m(c 2^{j+1})^2\le C L_j^{2p}$, gives
\begin{equation}\label{eq:hessian}
 \norm{\nabla f}_2^2+\norm{D^2 V f}_2^2
 \le C \norm{\Delta f}_1\left(\linf f+\sum_{j\ge0}\Omega_j(f)\right).
\end{equation}
For the low frequencies use $\norm{\nabla f}_2^2\le\linf f\norm{\Delta f}_1$.
The same summation starting at $J$ controls the high-frequency part
by a constant times
\[
 \norm{\Delta f}_1\left(L_J^{2p}\Omega_J(f)
                 +\sum_{j>J}(L_j^{2p}-L_{j-1}^{2p})\Omega_j(f)\right).
\]
This tends to zero uniformly on bounded subsets of $\mathcal X_a$
because $\Omega_J(f)\le\norm f_{\mathcal D_a}/(J+1)$ and the
second term inside the parentheses is bounded by
\[
 \sup_{j>J}(L_j^{2p}-L_{j-1}^{2p})\,\norm f_{\mathcal D_a}.
\]

Write $H=D^2\theta$. It satisfies
\begin{equation}\label{eq:Heq}
 (\partial_t+u\cdot\nabla)H=
 -(Du)^\top H-H Du-\sum_{b=1}^2 (\partial_b\theta)D^2 u_b .
\end{equation}
On a finite interval $[0,S]$, the last forcing has $L^1$ norm
bounded by $C_S\norm H_1$ by Cauchy--Schwarz and
\eqref{eq:hessian}. Here $C_S$ uses only the initial norm and the
interval, by \eqref{eq:dini-flow}. Transport and Gronwall give
a common bound on the Hessian in $L^\infty_t L^1_x$.
The first derivative in $L^1$ is controlled by its own transport
equation with coefficient $\linf{Du}$. This gives all uniform
$\mathcal X_a$ estimates for smooth approximations.

\subsection{Strong convergence and dependence on the datum}

Smooth compactly supported functions are dense in $\mathcal X_a$.
A uniformly continuous integrable function vanishes at infinity.
For cutoffs $\chi(x/R)$ equal to one on $|x|\le R$ and supported
on $|x|\le2R$, the modulus of the discarded part is bounded by
$\Omega_j(f)+C2^{-j}\linf f$ for $R\ge1$.
Each fixed modulus tends to zero by uniform convergence of the
cutoffs applied to $f$. Dominated summation, the ordinary Sobolev
cutoff argument and then mollification give density. Mollification
uses the bound $2\Omega_j(f)$ for the moduli of the difference.
In particular \eqref{eq:hessian} passes to $\mathcal X_a$.

Take smooth compact data converging in $\mathcal X_a$.
Their global solutions exist by Theorem~\ref{thm:continuation}.
On $[0,S]$ speed is uniformly bounded by \eqref{eq:soft} and the
flow and inverse flow have a common Lipschitz bound by
\eqref{eq:dini-flow}. This gives equicontinuity in space and time
of the transported scalars. For time increments, transport a point
between the two times, using the speed bound, then use the common
spatial modulus. The $L^1$ and uniform tails at spatial infinity
are small uniformly by area preservation and bounded displacement
applied to the converging initial sequence. Arzel\`a--Ascoli gives a
subsequence converging in $C([0,S],L^1\cap C_0)$, hence in
$C([0,S],L^2)$. The uniform tails of the transported modulus sums
upgrade this to convergence in $C([0,S],\mathcal D_a)$. By
\eqref{eq:mod-band} and \eqref{eq:soft} velocities converge in
$C([0,S],C_b^1)$. The equation passes to the limit in distributions.
The forward and inverse flows converge with their first derivatives
uniformly, by their variational equations. Here the limiting velocity
gradient is uniformly continuous on the slab since it is a uniform
limit of uniformly continuous functions. The limiting flow preserves
area and gives the transport formula.

It remains to verify strong convergence of the Hessians. By
\eqref{eq:tail-est}, the subsequent uniform tail estimate, and
strong $L^2$ convergence on the low frequencies, the scalar gradients
and velocity Hessians are Cauchy in $C([0,S],L^2)$. Their limits
are the respective distributional derivatives by testing against
compactly supported smooth functions. Thus the last term
of \eqref{eq:Heq} converges in $C([0,S],L^1)$.
Pull back the equation by the respective flows. The coefficients
converge uniformly and the forcing terms still converge in
$C([0,S],L^1)$.
Indeed composition with uniformly converging area-preserving maps
of uniformly bounded displacement preserves such convergence.
Approximate the limiting continuous $L^1$-valued curve uniformly
by finite sums of continuous time functions times compact smooth
spatial functions, then use the isometry on the error.
Gronwall for the resulting matrix equations gives convergence of
the pulled-back Hessians in $C([0,S],L^1)$. Compose back by the
inverse flows and use the same argument for the first derivatives.
The limits are the distributional derivatives of the limiting scalar.
Thus convergence holds in $C([0,S],\mathcal X_a)$.

The limit satisfies the reference hypotheses of
Proposition~\ref{prop:weak} by \eqref{eq:hessian}. Uniqueness identifies
all subsequential limits, and the solutions on different intervals
agree. For continuous dependence, given a converging sequence of
general initial data, approximate each datum by a smooth one so that
the errors in both the initial norm and the already constructed
solution norms on $[0,S]$ tend to zero. Apply the preceding convergence
result to this smooth sequence. This proves the first part of
Theorem~\ref{thm:dini}.

%% file: 10-reversal.tex
\section{A single rough datum with finite-time loss of Lipschitz velocity}
\label{sec:reverse}

Fix $a\in[0,1]$. In this section $m=\mone_p$ with $p>0$ or
$m=\mtwo_p$ with $p>a$. We construct the solution in the second
part of Theorem~\ref{thm:dini}. Start at the singular trace and
evolve in a time variable $s$ from zero to $T$. We will reverse
time and negate both fields at the end. We first work with smooth
finite sums. All constants in the estimates will be independent
of the last retained index.

\subsection{Supports, amplitudes and the direction of the strain}

Let $\phi\in C^\infty_c(\R^2)$ be odd in each coordinate,
nonnegative in the first quadrant and of maximum one there.
Choose its support in $(1,6/5)^2$ and the three reflected squares.
For all sufficiently large integers $j$ put
\begin{equation}\label{eq:layers}
 \begin{gathered}
 r_j=2^{-j},\quad N_j=m(2^j),\quad l_j=\log\log j,\quad
 \rho_j=l_j^{-1},\quad A_j=\frac{l_j}{j\log j\,N_j},\\
 F_j(x)=A_j\phi\!\left(\frac{x_1}{\rho_j r_j},\frac{x_2}{r_j}\right).
 \end{gathered}
\end{equation}
The supports are disjoint. For $J\le j\le K$ let $f_j(s)$ be
the transport of $F_j$ by the common smooth solution starting
at $\sum_{j=J}^K F_j$. Set $v_j=V_m f_j$ and $v=\sum v_j$.
Area, sign and both reflections are preserved for each layer by
the common flow. For a constant $D>2$, to be fixed before $J$,
write $G_j=l_j^D$. Work on an interval in $[0,T]$ where
\begin{equation}\label{eq:tube}
 r_j/G_j\le |x_i|\le G_j r_j
 \quad(i=1,2,\ x\in\supp f_j(s)),\qquad
 \linf{\nabla f_j(s)}\le A_j G_j/r_j.
\end{equation}
These bounds hold strictly at $s=0$ once $J$ is large enough.
We choose it so all supports are in the sign disk of
\eqref{eq:hr}. By symmetry, incompressibility and
Proposition~\ref{prop:mixed},
\[
 Dv_j(s,0)=\operatorname{diag}(-q_j(s),q_j(s)),\qquad
 q_j(s)=\int |x_1x_2|h_*(|x|)|f_j(s,x)|\dd x>0 .
\]
Throughout this section $q_j$ denotes a strain, not a squared
frequency. At $s=0$ the factor $|x_1x_2|$ is comparable to
$\rho_j r_j^2$ on the support. Changing variables in \eqref{eq:layers}
and using \eqref{eq:hr} gives
\begin{equation}\label{eq:seed}
 q_j(0)\asymp A_j N_j\rho_j^2
       =\frac1{j\log j\log\log j}.
\end{equation}
In particular the initial sum of these rates is unbounded as
$K\to\infty$.

\subsection{A uniform estimate on each annulus}
Write $P_j=\sum_{J\le i<j}q_i$ and set unretained layers equal to
zero, including in the estimates below. Denote by
$B_j=\operatorname{diag}(-P_j,P_j)$ the linear field derivative
created at the center by the larger layers.

\begin{lemma}\label{lem:shell}
Under \eqref{eq:tube}, after increasing $J$ depending on $D$,
\begin{align}
 \linf{v_i}&\le C A_iN_i r_i,\qquad
 \linf{Dv_i}\le C A_iN_i(1+G_i),\label{eq:oneband}\\
 |Dv(s,x)-B_j(s)|_{\rm op}&\le j^{-2/3}
  \quad\text{if }\ r_j/(2G_j)\le |x|\le 3G_j r_j,\qquad j\ge J .
 \label{eq:shell}
\end{align}
In \eqref{eq:shell} we can retain any subset of indices in both
sums on the given supports. The same bound holds also for $j\ge J/2$
provided $J$ is sufficiently large. On the support of the $j$th
layer one has
\begin{equation}\label{eq:quotient}
 \left|\frac{v^{(1)}(s,x)}{x_1}+P_j(s)\right|
 +\left|\frac{v^{(2)}(s,x)}{x_2}-P_j(s)\right|\le j^{-1/2},
\end{equation}
where $v^{(1)},v^{(2)}$ designate the two components of the total
velocity.
\end{lemma}

\begin{proof}
For \eqref{eq:oneband} split the velocity kernel by a smooth
cutoff at $r_i$. The inner part has $L^1$ norm at most $C r_i N_i$
by \eqref{eq:globalK} and \eqref{eq:moderate}. Put the derivative
on the scalar for this part. The outer part and its first derivative
are bounded respectively by $C N_i/r_i$ and $C N_i/r_i^2$,
including the cutoff terms. Use
$\norm{f_i(s)}_1\le C A_i r_i^2$ by transport.

If $|x|\le r_i/(2G_i)$, every point of the segment to zero is
separated from the layer by at least $r_i/(2G_i)$. Thus
\[
 |Dv_i(s,x)-Dv_i(s,0)|_{\rm op}
      \le C A_i N_i G_i^3 |x|/r_i .
\]
Here $m(2G_i/r_i)\le C N_i$ follows directly from the logarithms
since $\log G_i=o(i)$. If $|x|\ge4 G_i r_i$,
\[
 |Dv_i(s,x)|_{\rm op}\le C A_iN_i (r_i/|x|)^2 .
\]
For a point in \eqref{eq:shell}, put $d_j=\lceil10\log_2 j\rceil$
and apply the first bound for $i<j-d_j$ and the second for $i>j+d_j$.
These ranges are valid since $G_i r_i$ is eventually decreasing and
$G_{j\pm d_j}/G_j\to1$. Using $A_i N_i\le1$, the errors sum to at
most $C(G_j^4 2^{-d_j}+G_j^2 2^{-2d_j})$ by geometric summation.
The middle indices, including any subtracted central derivatives,
cost at most $C l_j(1+G_{2j})/j$ by \eqref{eq:oneband}.
All three terms are $o(j^{-2/3})$ for fixed $D$. This argument
works for $j\ge J/2$ by taking $J$ sufficiently large, with omitted
indices contributing zero. To get \eqref{eq:quotient} integrate
each diagonal derivative from its corresponding axis. The other
coordinate has magnitude at least $r_j/G_j$ on this segment, so it
stays in the annulus.
\end{proof}

\subsection{The evolution of the rates}

At a point of the moving support of layer $j$, equation
\eqref{eq:quotient} and $P_j\ge0$ give
\[
 |x_1(s)/x_2(s)|\le 2\rho_j\exp(2T j^{-1/2}).
\]
Let $r=|x|$. Along the same trajectory the logarithmic derivative of
the positive integrand weight $|x_1x_2|h_*(r)$ is
\[
 \frac{rh_*'(r)}{h_*(r)}
       \frac{x_2^2-x_1^2}{r^2}\,P_j+O(j^{-1/2}).
\]
Here the two terms in the logarithmic derivative of $|x_1x_2|$
cancel to the indicated accuracy. Differentiating the integral for
$q_j$ in material coordinates is legitimate since this layer stays
off both axes. By \eqref{eq:hr} we obtain
\begin{equation}\label{eq:qd}
 q_j'=(-b_j P_j+E_j)q_j,\qquad
 3\le b_j\le5,\quad b_j\to4,\quad |E_j|\le C j^{-1/2},
\end{equation}
uniformly in the upper index and in time, for $J$ sufficiently large.
Consequently $q_j(s)\le2q_j(0)$ on the interval in question.

The sum of the initial rates through $j$ is at most
$C\log l_j$ by \eqref{eq:seed}. Thus on each layer the operator
norm of the velocity gradient and the two absolute logarithmic
coordinate velocities are at most $C_0\log l_j$. The constant $C_0$
can be fixed independently of $D,T$ and $J$ since the only requirements
on the errors were met by increasing $J$. Integrating the coordinate
and gradient equations costs at most $l_j^{C_0T}$. Choose first
$D>C_0T+3$, then $J$ sufficiently large. Initial gradients are
bounded by $C A_j l_j/r_j$ and the initial coordinates have magnitudes
between $r_j/l_j$ and $2r_j$. Thus the assumed estimates
\eqref{eq:tube} improve by a factor of two on both sides. A first
failure of the bounds is impossible. For any finite $K$ the scalar
gradient remains bounded under these estimates. Continuation proves
that each finite solution is smooth through $T$.

\subsection{Separation, second derivatives and strong limits}

The bounds on the moving layers imply separation, even though the
radial intervals in \eqref{eq:tube} overlap. Initially the distance
from the $j$th support to all others is at least $c r_j$, as is
seen from the absolute vertical coordinates. At every time, a ball
of radius $r_j/(4G_j)$ about any one trajectory on that support
lies in the annulus in \eqref{eq:shell}. Throughout this ball
$|Dv|_{\rm op}\le C_0\log l_j$, increasing $C_0$ harmlessly
for this estimate. Apply the differential inequality for separation
from any other trajectory starting at its last entry into the ball
moving with the first one. The two supports are therefore separated
by at least
\begin{equation}\label{eq:gap}
 d_j=c r_j l_j^{-D-C_0T}.
\end{equation}

For each fixed $j$, on its support the velocity of all other layers
has derivatives of every fixed order bounded independently of $K$.
Use \eqref{eq:gap}, the off-origin kernel bounds and the uniform
mass. For the self-interaction use \eqref{eq:soft}. Successive
spatial differentiation of the transport equation gives uniform
bounds on derivatives of $f_j$ of every order at fixed $j$. Indeed
the new highest derivative enters linearly and the lower ones are
already bounded. Outside the support the bounds hold trivially.
One more spatial derivative gives time equicontinuity of each
fixed spatial derivative.

We need a quantitative Hessian bound as $j\to\infty$. On the $j$th
support, the contribution to $D^2 v$ from layers $i\ge j/2$, $i\ne j$,
is at most
\[
 C A_j\int_{d_j}^1 r^{-2}m(1/r)\dd r+C
    \le C A_j N_j/d_j+C\le C/r_j .
\]
The first inequality uses disjoint supports and
$\sup_{i\ge j/2} A_i\le C A_j$. The second uses
$m(1/d_j)\le C N_j$, and the last follows from
$A_jN_j=l_j/(j\log j)$, which absorbs every fixed power of $l_j$.
Larger layers with $i<j/2$ are at distance at least $r_i/(2G_i)$.
Their sum is bounded by $C\sum_{i<j/2} A_i N_iG_i^3/r_i\le C/r_j$.
For the same layer, a cutoff at $r_j$ as in \eqref{eq:oneband}
gives
\[
 \linf{D^2 v_j}\le C r_j N_j\linf{D^2 f_j}+C A_j N_j/r_j .
\]
The analogue of \eqref{eq:Heq} along trajectories of $v$, with
$H=D^2 f_j$, thus gives for $B_j^*=r_j^2\linf{D^2 f_j}/A_j$,
in integral form,
\[
 (B_j^*)'\le C(\log l_j+A_jN_jG_j)B_j^*+C G_j,\qquad
 B_j^*(0)\le C l_j^2 .
\]
Gronwall gives $B_j^*\le C l_j^b$ for some fixed $b$ depending
on the parameters but independent of $j,K$. Since the area of
each support is at most $C r_j^2$, we have
\begin{equation}\label{eq:w21}
 \sup_s\norm{f_j(s)}_{W^{2,1}}\le C A_j l_j^{b'}
\end{equation}
with another fixed exponent $b'$. This is summable. In the double
case use $N_j\asymp(\log j)^p$ with $p>0$, and in the single case
use $N_j\asymp j^p$.

For a sum over any subset $I$ of indices $j\ge n\ge J$, at most
two layers contribute to a spatial difference. Hence
\[
 \Omega_k\left(\sum_{j\in I} f_j(s)\right)
  \le C\sup_{j\ge n} A_j\min(1,G_j2^{j-k})
  \le\begin{cases} C A_n & (k<n),\\ C A_k G_k & (k\ge n). \end{cases}
\]
Indeed $A_j$ decreases eventually and for $j\le k$ the ratio
$A_j/A_k$ is bounded by a fixed polynomial in $1+k-j$. This
follows from \eqref{eq:moderate} and $k/j\le1+k-j$.
The $\mathcal D_a$ norm is therefore at most
\begin{equation}\label{eq:dinineg}
 C n L_n^a A_n+C\sum_{k\ge n} L_k^a A_k G_k \longrightarrow0 .
\end{equation}
For the double powers the series is controlled by
$C\sum l_k^{D+1}/[k(\log k)^{1+p-a}]$, which converges precisely
in the range used here. For the single powers there is an extra
factor $k^{-p}$ relative to $1/k$, so it converges for every $p>0$.

By diagonal selection each fixed $f_j$ converges along a subsequence
$K\to\infty$ in the continuous-time topology for every spatial $C^k$
norm. Denote the limits by the same letters. The uniform tails
\eqref{eq:w21} and \eqref{eq:dinineg} give convergence of the sums
in $C([0,T],\mathcal X_a)$. Write $F_*=\sum_{j\ge J} f_j$ for the
limiting scalar curve. Choosing $J$ large enough at the outset makes
the norms of both the sums and the limit less than $\varepsilon$.
All supports remain in a single compact disk. The velocities converge
uniformly by \eqref{eq:soft} and with all spatial derivatives on
compact sets off zero by separation from the tail. The equation passes
in distributions. Off zero the scalar is locally a finite sum.
The identities on each fixed layer also pass to the limit. In
particular the rate equation \eqref{eq:qd} holds, since its weighted
integrals involve $f_j$ and $v$ on a fixed region away from zero.
Every layer attains its amplitude $A_j$ at distance at most
$2G_j r_j$ from zero, since this is true of every finite solution
and the distinct layers remain separated. Since $F_*(s,0)=0$,
no positive power of the distance bounds its increment from zero
at any time.

\subsection{The time law at the singular point}

For the limiting layers put $Q_n=\sum_{j=J}^n q_j$. For every
$0<\delta<1$ there is $C_\delta>0$, independent of $n,s$, with
\begin{equation}\label{eq:ric}
        |Q'_n+2Q_n^2|\le\delta Q_n^2+C_\delta Q_n .
\end{equation}
Indeed $2\sum_{j=J}^n q_j P_j=Q_n^2-\sum_{j=J}^n q_j^2$ and
$\sum q_j^2\le C Q_n$ by \eqref{eq:seed} and $q_j(s)\le2q_j(0)$.
Use $|b_j-4|\le 2\delta$ for all sufficiently large indices in
\eqref{eq:qd}. The remaining finitely many $P_j$ are uniformly
bounded, so their terms cost at most $C_\delta Q_n$.

All $Q_n$ are positive. Divide by $Q_n^2$ and integrate the two
linear inequalities for $1/Q_n$ to obtain, writing $C=C_\delta$,
\begin{equation}\label{eq:squeeze}
 (2-\delta)\frac{1-\e^{-Cs}}{C}+\frac{\e^{-Cs}}{Q_n(0)}
 \le \frac1{Q_n(s)}
 \le (2+\delta)\frac{\e^{Cs}-1}{C}+\frac{\e^{Cs}}{Q_n(0)} .
\end{equation}
Since $Q_n(0)\to\infty$, the increasing limit $Q(s)$ is finite for
$s>0$. Taking $n\to\infty$, then $s\downarrow0$, then
$\delta\downarrow0$ in \eqref{eq:squeeze} yields
\begin{equation}\label{eq:Q}
                      \lim_{s\downarrow0}s Q(s)=1/2 .
\end{equation}

For $s\ge s_0>0$ the rate sums converge uniformly by
$q_j(s)\le2q_j(s_0)$ from \eqref{eq:qd}. To pass to the full
velocity gradient, for any $n'>n$ the shell estimates give
\[
 \sup_x\left|D\sum_{i=n+1}^{n'}v_i(s,x)\right|_{\rm op}
    \le Q_{n'}(s)-Q_n(s)+o_{n\to\infty}(1)
\]
uniformly in $s,n'$. For $0<|x|\le 2^{-n/2}$ use
\eqref{eq:shell} with a dyadic index $j\ge\lfloor n/2\rfloor$
and omit all indices outside $(n,n']$. At zero use the central
identity. For larger distances use the exterior estimate
$C\sum_{i>n} A_i N_i 2^{n-2i}$. Thus $v\in C((0,T],C_b^1)$.
The same estimates on the whole sum yield
\begin{equation}\label{eq:maxQ}
 Dv(s,0)=\operatorname{diag}(-Q(s),Q(s)),\qquad
 Q(s)\le\sup_x|Dv(s,x)|_{\rm op}\le Q(s)+C_J.
\end{equation}
For the last inequality use \eqref{eq:shell} at small distances
and the uniform separation of the tail from all points outside
a fixed smaller disk, with \eqref{eq:oneband} for finitely many
remaining layers.

At $s=0$, consider the second component of the velocity at $(0,y)$
divided by $y>0$. Each layer contributes nonnegatively for all small
$y$. Indeed, pair the two signs of the vertical source coordinate
$z_2$ to get, for $z_2>0$, the factor
\[
  z_1 F_j(z)
  \left[k\big(\sqrt{z_1^2+(y-z_2)^2}\big)
       -k\big(\sqrt{z_1^2+(y+z_2)^2}\big)\right]\ge0 .
\]
All distances are in the region of strict decrease of $k$ after
choosing $J$ large. The quotient of each layer tends to $q_j(0)$.
Taking arbitrarily long finite partial sums proves divergence of
the quotient for $v(0)$.

Finally set
\[
 \theta(t,x)=-F_*(T-t,x),\qquad u(t,x)=-v(T-t,x).
\]
Linearity of $V_m$ and the two signs in the nonlinear term give the
required forward equation. Equations \eqref{eq:Q} and \eqref{eq:maxQ}
prove \eqref{eq:halflimit}. By \eqref{eq:w21} and the elementary
embedding $W^{2,1}(\R^2)\subset H^1(\R^2)$, the scalar is bounded
in $H^1$. For this embedding use the planar inequality
$\norm g_2\le C\norm{\nabla g}_1$ on the scalar and its first
derivatives.
Apply Proposition~\ref{prop:weak} on every $[0,T']$ with $T'<T$.
Equality at $T$ follows from the continuous distributional traces.
This completes the proof of Theorem~\ref{thm:dini}.

\begin{corollary}\label{cor:approx}
In the second part of Theorem~\ref{thm:dini}, the solution just
constructed can be approximated in $C([0,T],\mathcal X_a)$ by
solutions with smooth compact data, smooth through $T$.
The initial velocities converge in $C_b^1$, and in fact the
velocities converge in $C([0,T'],C_b^1)$ for every $T'<T$.
The terminal velocity gradients at the origin tend to infinity
in norm.
\end{corollary}
\begin{proof}
Use the smooth finite sums from the construction along its convergent
subsequence and apply the same reversal. It remains to obtain
$C_b^1$ convergence away from $s=0$ uniformly in the upper cutoff.
The rate bounds \eqref{eq:ric} and \eqref{eq:squeeze} hold with the
same constants for every partial sum of any finite approximation,
since \eqref{eq:qd} holds there for each actual layer.
Take $\delta=1/2$. For $j>J$ integrate the lower bound on $P_j$
from the right inequality of \eqref{eq:squeeze}, obtaining
\[
 \int_0^s P_j(v)\dd v
 \ge \frac{1}{2+\delta}
    \log\!\left(1+(2+\delta)P_j(0)(1-\e^{-Cs})/C\right).
\]
Thus for $s\ge s_0>0$ the inequality $b_j\ge3$ gives
\[
 q_j(s)\le C_{s_0} q_j(0)(1+P_j(0))^{-6/5}.
\]
The majorant is summable, since $q_j(0)$ are bounded increments
of the increasing diverging sum $P_j(0)$. Compare each term with
a fixed multiple of the integral of $(1+x)^{-6/5}$ over the
corresponding increment. Apply the preceding derivative estimate
for tails to the finite solutions. The same-layer convergence in
smooth spatial norms handles every fixed finite collection.
Finally the gradient at $s=0$ has norm $\sum_{j=J}^K q_j(0)$
at the origin, which diverges by \eqref{eq:seed}.
\end{proof}

%% file: 12-inflation.tex
\section{Velocity gradient inflation on a prescribed time interval}\label{sec:pulse}

We first establish the Euler limit. We then work entirely in the
Euler equation to construct the reference motion. Two different
scales enter this argument. The scale of an inserted Euler annulus
is chosen after all larger annuli have been fixed. The dilation
that transfers the construction to \eqref{eq:model} is chosen last.

\subsection{A limit on fixed time intervals}

\begin{proposition}\label{prop:shadow}
Let $f\in C_c^\infty(\R^2)$ and let $(\theta,u)$ be its Euler
solution, with the sign in \eqref{eq:fourier}. For $m$ as in
\eqref{eq:families} put
\[
 n_L(r)=\frac{m(Lr)}{m(L)},\quad
 g_L(x)=\frac{f(Lx)}{m(L)},\qquad L\ge1 .
\]
For any $S>0$ and all sufficiently large $L$, the smooth
$n_L$-solution $(\eta_L,v_L)$ with datum $f$ exists on $[0,S]$.
For each fixed nonnegative integer $k$,
\begin{equation}\label{eq:shadow}
 \sup_{0\le t\le S}\big(
 \norm{\eta_L-\theta}_{C_b^k}+\norm{v_L-u}_{C_b^k}\big)\longrightarrow 0.
\end{equation}
There is a common compact support for all the scalars. The solution
for the original multiplier with datum $g_L$ is
\begin{equation}\label{eq:back}
 \Theta_L(t,x)=m(L)^{-1}\eta_L(t,Lx),\qquad
 U_L(t,x)=L^{-1}v_L(t,Lx).
\end{equation}
\end{proposition}

\begin{proof}
The change of variables $\xi=L\zeta$ in \eqref{eq:fourier} gives
\eqref{eq:back} in both directions, including the initial condition.
For each fixed $L$ this also transfers Proposition~\ref{prop:local}.
For $r>0$, $n_L(r)\to1$ and, uniformly for all sufficiently large $L$,
\[
  0<n_L(r)\le1\quad(r\le1),\qquad n_L(r)\le2\sqrt r\quad(r\ge1).
\]
Indeed $m(4s)\le2m(s)$ for $s$ sufficiently large. Iterate and use
monotonicity. The kernels for $n_L$ are $K(L^{-1}x)/(L m(L))$.
By \eqref{eq:globalK} their absolute values are bounded by
$C|x|^{-3/2}$ for $|x|\le1$ and by $C|x|^{-1}$ otherwise.
The same estimates with an extra factor $|x|^{-k}$ hold for the
derivatives of order $k$. Thus \eqref{eq:soft} is uniform.
By conservation of mass in absolute value and of amplitude, the
speeds are bounded, hence so are the support radii through time $S$
for as long as the solutions exist.

For every fixed $k$, the quantity
\[
 b_L=\sup_{[0,S]}\norm{(V_{n_L}-V_1)\theta(t)}_{C_b^k}
\]
tends to zero by dominated convergence. In the Fourier integral one
can take a majorant $C_{k,S}|\xi|^{-1}(1+|\xi|)^{-3}$ for the whole
interval by the uniform Schwartz bounds. On the common support
class, \eqref{eq:soft} bounds $V_{n_L}$ on each $C_b^k$.
For $w=\eta_L-\theta$ we have
\[
 (\partial_t+v_L\cdot\nabla)w
    =-(V_{n_L}w+(V_{n_L}-V_1)\theta)\cdot\nabla\theta .
\]
Take $k\ge1$. As long as $\norm w_{C_b^k}\le1$, all velocity
derivatives through order $k$ are bounded independently of $L$.
After differentiating up to $k$ times, each transport commutator
contains at least one derivative on $v_L$ and at most $k$ on $w$.
Integration along the characteristics of $v_L$ gives
\[
 \norm{w(t)}_{C_b^k}
 \le C_{S,k}\int_0^t(\norm{w(s)}_{C_b^k}+b_L)\dd s .
\]
Gronwall improves the unit bound to $C'_{S,k}b_L<1/2$ for large $L$.
Thus neither a first contact nor a finite maximal endpoint before or
at $S$ is possible, using continuation at bounded first derivative.
This proves \eqref{eq:shadow}.
\end{proof}

The energy has the exact critical scaling
$\mathcal E_m(\Theta_L(t))=\mathcal E_{n_L}(\eta_L(t))$.
In particular
\begin{equation}\label{eq:energy-limit}
 \sup_{[0,S]}\left|\mathcal E_m(\Theta_L(t))-
                    (2\pi)^2\norm{\nabla\theta(t)}_2^2\right|\to0 .
\end{equation}
Indeed the Fourier transforms converge uniformly by common support and
\eqref{eq:shadow}, and the contribution of $|\xi|\ge R>1$ is bounded
by $C/R$ times a uniform fourth Fourier moment, using $n_L^2\le4|\xi|$
there and Plancherel. On the remaining ball apply dominated
convergence to the symbol error. No mean condition is used.

\subsection{A balanced Euler annulus}

In this subsection and the next, use $m=1$. All scalars in the
construction are smooth, compactly supported off zero and odd in
both coordinates. At the origin the velocity vanishes, its derivative
is $\operatorname{diag}(-q,q)$, and
\begin{equation}\label{eq:moment}
 q(t)=\mathcal H(\theta(t)),\qquad
 \mathcal H(g)=\frac1\pi\int_{\R^2}
       \frac{x_1x_2}{|x|^4}\,g(x)\dd x,\qquad
 b(t)=\int_0^t q(s)\dd s .
\end{equation}
This follows directly from $K_E=-Jx/(2\pi|x|^2)$. At each fixed
finite time the support still misses a neighborhood of zero.

Let $\chi\in C_c^\infty((1,9))$ be nonnegative and nonzero. Take
\[
 F(x)=(x_1^2-x_2^2)x_1x_2\chi(|x|^2),\qquad
 D_s(x)=(\e^s x_1,\e^{-s}x_2).
\]
Then for some $d>0$,
\begin{equation}\label{eq:response}
 \mathcal H(F)=0,\qquad
 \mathcal H(F\circ D_s)\ge d s\quad(0\le s\le1).
\end{equation}
Exchange the coordinates for the first identity. For the second,
change variables by $D_s$ and average the resulting integrand with
its coordinate exchange. Put $P=\e^{-2s}x_1^2+\e^{2s}x_2^2$ and
$Q=\e^{2s}x_1^2+\e^{-2s}x_2^2$. The averaged integrand is
\[
 \frac{(x_1x_2)^2\chi(|x|^2)}{2\pi}
 (x_1^2-x_2^2)^2(\e^{2s}-\e^{-2s})
 \frac{P+Q}{P^2 Q^2}.
\]
On the support the last ratio is bounded below by a positive
constant, proving the assertion.

\begin{lemma}\label{lem:insert}
There is a constant $C$ depending only on $F$ with the following
property. Consider an Euler solution as above with initial scalar
$f$, on $[0,T]$ with $\mathcal L(u(t))\le M$, $M\ge1$, $MT\le1$.
Fix $c>0$. For every sufficiently large $l$, let $(\eta,v)$ be the
Euler solution with initial scalar $f+cF(l\,\cdot)$. If
$\mathcal L(v(t))\le M$ on this interval too, then
\begin{equation}\label{eq:insert}
 \left|\mathcal H(\eta(t))-q(t)
    -c\mathcal H(F\circ D_{b(t)})\right|\le Cc^2 t \qquad(0\le t\le T).
\end{equation}
The threshold for $l$ may depend on the reference solution, $M,T,c$.
\end{lemma}

\begin{proof}
The origin is fixed. In either flow, the distance in maximum norm to
the origin changes by a factor between $1/3$ and $3$ between any two
times. Split $\eta=g+h$ into the transports by $v$ of $f$ and of
$cF(l\,\cdot)$, respectively. Thus $g$ and $\theta$ have supports
in a fixed annulus outside zero, while $h$ is supported in a fixed
annulus in the variable $z=lx$. Write $C_*$ for constants that may
depend on the reference. Direct integration of $|K_E|$ gives
\[
 \linf{V_1h}\le Cc/l,\qquad
 \sup_{\supp\nabla\theta(t)}|V_1h|\le C_*c/l^2,\qquad
 \linf{V_1(g-\theta)}\le C_*\linf{g-\theta}.
\]
Since $(\partial_t+v\cdot\nabla)(g-\theta)=(u-v)\cdot\nabla\theta$,
Gronwall gives
\[
 \linf{g(t)-\theta(t)}+|\mathcal H(g(t)-\theta(t))|\le C_*ct/l^2.
\]
In particular, for $|z|_\square$ bounded by any fixed constant
depending only on $F$, Taylor's theorem at zero gives
\[
 |l v(t,z/l)-Du(t,0)z|_\square
   \le Cc+C_*(ct+1)/l \le C'c
\]
for large $l$. Here $C'$ is independent of the reference.

Let $X(s;t,z)$ be the backward characteristic for the scaled velocity
$l v(s,\cdot/l)$ ending at $z$. Whenever either
$h(t,z/l)$ or $F(D_{b(t)}z)$ is nonzero, $z$ belongs to a fixed
annulus, since $|b|\le1$. The entire path lies in a fixed ball.
Variation of constants for the diagonal linear system, whose
propagator has norm at most $\e^{MT}$, now gives
\[
 |X(0;t,z)-D_{b(t)}z|_\square\le Cct.
\]
It follows that $|h(t,z/l)-c F(D_{b(t)}z)|\le Cc^2t$. Integrate
against the kernel in \eqref{eq:moment} on the fixed annulus and
use its dilation invariance including area. Taking $l$ large enough
that $C_*/l^2\le c$ absorbs the exterior error as well.
\end{proof}

\subsection{A finite iteration with a critical energy bound}

Write $E(f)=\int\norm{Df(x)}_{\square\to\R}^2\dd x$.
Given $a,M>0$ with $a<1\le M$, we show that some smooth Euler
solution of the above type satisfies
\begin{equation}\label{eq:pulseEuler}
 \mathcal L(u(0))<a,\quad E(f)\le a,\quad
 \mathcal L(u(t_*))>M
\end{equation}
for an arbitrarily short positive time $t_*$. Start from a small
positive multiple of $x_1x_2\chi(|x|^2)$ with initial velocity
gradient and energy at most $a/4$. Since $q(0)>0$, there are
$\beta,T>0$ with $q(t)\ge\beta$ on $[0,T]$. Shorten $T$ as desired
so that $MT\le1$.

Suppose that every solution from the stated class satisfying the
first two bounds in \eqref{eq:pulseEuler} stays below or at $M$
through $T$. We will maintain
\[
 \mathcal L(u(0))<a,\quad 0<q(0)\le a/4,\quad
 q(t)\ge\beta\quad(0\le t\le T),\qquad
 E(f)\le a/4+\frac{a}{4M}q(T).
\]
In particular $E(f)\le a/2$ under the cap. Choose $c>0$ so small
that
\begin{align*}
 c\,\mathcal L(V_1F)&<a/4,\qquad Cc\le d\beta/2,\\
 c^2 E(F)&\le\min\{a/4,(a/(4M))c d\beta T/2\}.
\end{align*}
This $c$ is kept fixed. For large enough $l$ the supports are
disjoint, so $E(f+cF(l\,\cdot))=E(f)+c^2E(F)$ exactly.
The initial velocity differential acquires the term $c D(V_1 F)(lx)$.
It vanishes at zero by \eqref{eq:response}. On a neighborhood of
zero the old differential has norm at most $a/2$. Off this
neighborhood the new term tends to zero uniformly by decay, so it
fits into the strict margin of the old bound. Thus the perturbed
solution satisfies both initial inequalities in \eqref{eq:pulseEuler}
and hence has the same cap. Now $1\ge b(t)\ge\beta t$ for the
reference. By \eqref{eq:response} and Lemma~\ref{lem:insert}, the
new rate is at least $q(t)+c d\beta t/2$. This preserves all four
bounds and increases the terminal rate by a fixed positive amount.
Finitely many iterations contradict the cap. This proves
\eqref{eq:pulseEuler}.

\subsection{Return to the prescribed multiplier}

\begin{proof}[Proof of Theorem~\ref{thm:pulse}]
Take $M=B+1$ in \eqref{eq:pulseEuler}. By choosing the window
short, arrange $t_*<S$ and $(B+2)t_*<\min(1,\eps)$. Stop at the
first time $T$ that the Euler velocity gradient norm reaches $B+1$.
Continuity and attainment at this level follow from joint smoothness
and uniform decay of the differential at infinity, since the support
of $\theta$ is bounded on $[0,S]$. The Euler solution continues
through $S$ independently of this choice. Up to $T$ the inverse flow
has Lipschitz constant at most $\e$ in maximum norm, hence
\[
 \norm{\nabla\theta(t)}_2^2\le E(\theta(t))\le \e^2 E(f)
\]
by area preservation. Also $\linf{\theta(t)}\le2a$ throughout
$[0,S]$, by the initial Euler curl identity and transport.

Now use Proposition~\ref{prop:shadow} with this fixed reference.
The differential of $U_L$ is $Dv_L(t,Lx)$.
The uniform approximation gives \eqref{eq:pulse} and the first
bound in \eqref{eq:pulseE} when $a$ is sufficiently small and $L$
is sufficiently large, in this order. It also gives
$\linf{\operatorname{curl} U_L}\le 2a+o(1)$ up to $S$.
By \eqref{eq:energy-limit} the squared homogeneous $H^2$ norm is
at most $\e^2a+o(1)$ up to $T$. Meanwhile
$\linf{U_L}=O(L^{-1})$, the scalar support radius is $O(L^{-1})$,
$\linf{\Theta_L}=O(m(L)^{-1})$, and for $b=0,1,2$,
\[
 \norm{D^b\Theta_L}_1=\frac{L^{b-2}}{m(L)}\norm{D^b\eta_L}_1=o(1)
\]
uniformly up to $S$.

To recover the inhomogeneous velocity norm, for $|\xi|\ge1$ use
$(1+|\xi|^2)^2\le4|\xi|^4$. At lower frequencies,
$\widehat{\Theta_L}(t,0)=0$ by oddness and
$|\widehat{\Theta_L}(t,\xi)|\le C L^{-1}\norm{\Theta_L(t)}_1|\xi|$.
Since $m(r)\le1$ for $r\le1$, \eqref{eq:fourier} bounds the
low-frequency energy by $o(1)$. Taking $a$ small enough also for
$4\e^2a<\eps^2$ gives the last assertion. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:weakmod}
The same solutions may be chosen to satisfy
\begin{equation}\label{eq:difference-weight}
 \sup_{0\le t\le S}\sum_{j\ge0}
    \big(m(2^{j+1})-m(2^j)\big)\Omega_j(\Theta_L(t))\le\eps.
\end{equation}
For $m=\mone_1$ this gives smallness in the ordinary Dini norm
throughout $[0,S]$ after reducing the tolerance.
\end{corollary}

\begin{proof}
Choose $J$ with $L\le 2^J<2L$.
The part with $j<J$ is at most $4a\,m(2^J)/m(L)$, by transport
and telescoping. For $j=J+k$, the spatial gradient bound on
$\eta_L$ gives an upper bound on the summand of
\[
 C_f 2^{-k}\big(n_L(2^{J+k+1}/L)-n_L(2^{J+k}/L)\big).
\]
For each fixed $k$ the difference tends to zero by monotonicity and
slow variation. The estimate $n_L(r)\le2\sqrt r$ for $r\ge1$
bounds the series by a summable geometric series independent of $L$.
This proves \eqref{eq:difference-weight}. For the single logarithm
the increments are between $\log(5/2)$ and $\log4$.
\end{proof}

There is also a direction of large compression. Apply
Theorem~\ref{thm:pulse} at threshold $2B+\eps$. For any trace-free
matrix $D$ with $|D_{21}-D_{12}|\le\eps$, if $e^T D e\ge-B|e|^2$
on the two axes and the two diagonals, then $|D_{11}|\le B$ and
$|D_{12}+D_{21}|\le2B$. Its maximum row sum is at most
$2B+\eps/2$. Hence at some point at time $T$ one of the four
directions satisfies $e^TDu\,e<-B|e|^2$.

The weight in \eqref{eq:difference-weight} measures changes of the
symbol between scales. The corresponding direct bound on the full
velocity derivative uses $m(2^j)$ itself, as in \eqref{eq:mod-band}.
This distinction matters even for a logarithm.

%% file: 08-formal.tex
\section{The formal statements and their proofs}\label{sec:formal}

The accompanying Lean~4 development gives a second proof of the
main results. The fifteen statements are in \code{Solution.lean},
in the namespace \code{LogEuler.Plane.Verified}. Their definitions
are reproduced independently in \code{Challenge.lean}. We describe
the precise correspondence, including two differences in the
arguments for Theorem~\ref{thm:dini}.

\subsection{Data, solutions and comparison}

On $\R\times\R$ the library uses the maximum norm.
The modulus on a Euclidean ball is bounded by the modulus on
the corresponding square. In the other direction, enlarge the
radius by a factor two. This shifts the summation in \eqref{eq:dini}
by one place, with bounded ratios of successive weights and an
initial term bounded by $2\linf f$. The predicate \code{XBound}
bounds the supremum, the weighted sum and each of the three
Sobolev seminorms separately. Its Sobolev condition uses a
pointwise convergent Schwartz sequence, Cauchy through order two
in $L^1$. This gives the usual weak derivatives by passage to the
limit. Conversely, cutoff and mollification give such approximations
for every $W^{2,1}$ function in its continuous representative.
Indeed for Schwartz $g$, integration in the two coordinates gives
$\linf g\le\norm{\partial_1\partial_2 g}_1$, so the approximations
converge uniformly. Discarding an initial segment allows any strict
upper bound on the limiting Sobolev norms. Thus these bounds induce
the stated topology, with arbitrarily small bounds in either
convention. The norm in the second limit of \eqref{eq:halflimit}
is explicitly Euclidean in \code{peakEuclid}.

The predicate \code{Solves} imposes \eqref{eq:fourier}, the initial
condition, continuity of the scalar in $\mathcal X_a$ and of the
velocity in $C_b$, and the time integral of transport tested against
each smooth, compactly supported spatial function. For these paths
the flux pairings are continuous, so separation of test variables
gives the distributional equation. The assertion \code{persistence}
constructs the solution map and proves continuous dependence.
Both \code{physical_uniqueness} and \code{weak_uniqueness} require
$C_b^1$ continuity of the reference velocity only on $[0,S)$.
The former gives pointwise equality of the two fields through $S$
for a second \code{Solves} path. The latter compares against a much
larger class expressed in Fourier variables.

Here is the passage from the competitors of Section~\ref{sec:weak}
to the predicate \code{Weak.Solution}. With $G=\widehat\theta$ and
$P_m(l)=m(|l|)/|l|^2$ off zero, the required identity for almost
every $k$ and all $t\in[0,S]$ is
\[
 G(t,k)=\widehat f(k)+\frac{1}{(2\pi)^2}
 \int_0^t\!\!\int_{\R^2}
 (l_1k_2-l_2k_1)P_m(l)G(s,l)G(s,k-l)\dd l\dd s .
\]
The two imaginary factors and the minus sign from the divergence
give the displayed sign. Plancherel gives a jointly measurable
$L^3_tL^2_k$ representative. The low frequency part of
$lP_m(l)G(s,l)$ is in $L^3_tL^1_l$ by the estimate at the start of
Section~\ref{sec:weak}. The high frequency part is in $L^3_tL^2_l$.
After convolution with $G$, the absolute majorants are therefore
in $L^{3/2}_t L^2_k$ and $L^{3/2}_t L^\infty_k$, respectively,
before multiplication by $k$. Approximating the velocity factors in the stated
$L^1_l$ and $L^2_l$ norms and the scalar in $L^2_k$ justifies
the product formula in distributions. On each bounded frequency set the right hand
side defines a continuous $L^2$ path, equal to the distributional
trace. Fubini gives the time primitive for almost every frequency.
Use that primitive to fix the representative at every time.
This change on a space-time null set leaves the convolutions unchanged
almost everywhere. By reflection and conjugation we can impose
Hermitian symmetry, taking zero on an exceptional symmetric set
of frequencies. For Euler, the uniform Fourier bound follows from
$L^\infty_tL^1_x$ and extends at almost every frequency by continuity
of the primitive. This proves the claimed inclusion. The translation
of general distributional competitors just given is an analytic
step in the paper. Lean derives the Fourier equation for the
reference from \code{Solves} and proves comparison for every
competitor in this Fourier class.

\subsection{A second construction for the loss theorem}

The statements \code{logarithmic_loss}, \code{double_logarithmic_loss}
and the specialization \code{single_loss} prove the second part
of Theorem~\ref{thm:dini} and Corollary~\ref{cor:approx}, including
both limits, failure of every positive H\"older bound at every time,
and comparison up to the terminal trace. The formal construction
uses successive finite groups of annuli. This allows the separation
within each group to depend on the entire preceding smooth solution.
We outline how the rate survives that choice.

Start in reversed time with the zero solution. Denote the velocity
after $n$ insertions by $v_n$, set $p_n(s)=\partial_2(v_n)_2(s,0)$
and write $w_n(s)=\exp(-4\int_0^s p_n(r)\dd r)$.
Given the smooth exterior solution at stage $n$, insert at $s=0$
the scalar
\[
 \sum_{j=0}^{N-1}\frac{F(L_j x)}{N\,m(L_j)},\qquad
 L_j=2^{\ell(N+j)} .
\]
Here $F$ is odd in each coordinate, nonnegative in the first
quadrant, supported where $\eta/4\le |x_1|\le\eta$ and
$1\le |x_2|\le2$, with $\mathcal H(F)=1$ in \eqref{eq:moment}.
First choose $\eta$ small, then $\ell$ large, then $N$ large.
In \code{Insert.Exterior.advance} the estimates hold for the new
solution on the entire interval $[0,T]$. For any prescribed
$d_n>0$ the change in the scalar has $\mathcal X_a$ size at most
$d_n$ in the formal convention and $\Delta_n=p_{n+1}-p_n$ satisfies
\[
 0\le\Delta_n,\qquad
 \e^{-24s}w_n(s)-d_n\le \Delta_n(s)\le w_n(s)+d_n,\qquad
 \mathcal L((v_{n+1}-v_n)(s))\le \Delta_n(s)+d_n .
\]
The scalar cost of the group is bounded by
$C_\ell\log^a(\e+N)/m(2^N)$, with the exterior and template fixed.
The factor $1/N$ in each amplitude is essential in estimating
the modulus of a sum on disjoint annuli. This bound tends to zero
in exactly the strict cases used here. In the central moment,
$m(L_j)$ cancels the denominator. The narrow vertical support
gives the factor $w_n$ by the fourth power of the distance in
\eqref{eq:moment}. At each spatial point at most one annulus
requires the estimate for the velocity on its own scale.
These estimates are proved before iterating the insertion.

Choose $d_n\le\min(\eps\,2^{-n-2},2^{-n-1})$. For
$M_n=\sum_{j<n} w_j$ the preceding bounds give
$\e^{-24s}M_n-1\le p_n\le M_n+1$. Since $w_j'=-4p_jw_j$ and
$0<w_j\le1$,
\[
 -2M_n^2-4M_n\le M_n'\le -2\e^{-24s}M_n^2+6M_n .
\]
Indeed $2\sum_{j<n}M_jw_j=M_n^2-\sum_{j<n}w_j^2$.
Integrating the reciprocal inequalities with $M_n(0)=n$,
then letting $n\to\infty$, gives $s\sup_n p_n(s)\to1/2$ as
$s\downarrow0$. The formal proof also controls the tails uniformly
on each $[s_0,T]$ with $s_0>0$. For a trace-free two by two matrix
the maximum absolute column and row sums agree. Their common value
bounds the Euclidean operator norm. Summing the differential bounds
and using the diagonal derivative at zero gives the same limit
for the spatial supremum. The construction preserves the vertical
axis velocity quotient at $s=0$ up to summable downward errors.
Since $p_n(0)\to\infty$, this yields divergence of the limiting
quotient. Time reversal with both signs changed gives
\eqref{eq:halflimit} and the negative terminal quotient.

\subsection{Smooth solutions and verification}

The statements \code{local_theory} and \code{double_regular}
treat smooth existence, uniqueness, continuation and the global
double logarithmic range. For Section~\ref{sec:pulse},
\code{euler_inflation}, \code{euler_limit} and
\code{energy_convergence} give the Euler construction and its
transfer. The statements \code{velocity_inflation},
\code{early_inflation} and \code{directional_strain} give the
short interval result, the prescribed interval including
\eqref{eq:difference-weight}, and a directional compression result.
The energy in \code{early_inflation} is \eqref{eq:velocity-energy}.
The statement \code{inhomogeneous} gives, in Fourier variables,
\[
 (2\pi)^2\norm{V_m g}_{H^2}^2\le C_m\norm g_1^2+4\mathcal E_m(g)
\]
for either family with $p>0$. Apply \code{early_inflation} with
a smaller tolerance $\delta\le\eps$ such that
$C_m\delta^2+4\delta\le(2\pi)^2\eps^2$. This yields the simultaneous
inhomogeneous bound in Theorem~\ref{thm:pulse}.

The development uses Lean 4.37.1 and a pinned Mathlib revision.
The default build checks the proofs independently of the specification
file. The application file \code{Acceptance.lean} also prints
the axioms of the fifteen results. The code is available at
\url{https://github.com/x-jn/log-euler-dini}.

\paragraph{Authorship and use of AI.}
Jianuo Xu set the research direction, mathematical objectives and
verification requirements. OpenAI Codex and its subagents carried
out the mathematical development, literature searches, writing,
Lean formalization and automated checks. No independent human
verification of the proofs or code is claimed. The original text
and proofs are released under CC BY 4.0.